\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{fancyhdr}

\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Sg}{\mathfrak S}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\T}{\mathcal T}
\DeclareMathOperator{\Var}{Var}

\title{Central M\"obius Divisor Sums and the\\Square-Root Transition in Goldbach's Problem}
\hypersetup{pdftitle={Central M\"obius Divisor Sums and the Square-Root Transition in Goldbach's Problem},pdfauthor={Muhamad Wakid}}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{Version 2 \enspace$\cdot$\enspace December 2026}

\begin{document}
\maketitle
\thispagestyle{fancy}

\begin{abstract}
For large even $N$ and a fixed nonzero nonnegative $w\in C_c^\infty((1/3,1/2))$, we study
\[
 A_D(N)=\sum_{N/3<p<N/2}(\log p)\,w(p/N)
 \sum_{d\mid N-p}\mu(d)\,(\log(D/d))_+ ,
\]
where $p$ runs over primes. Put $L=\log N$, $\ell=\log L$, $c_w=\int w$ and
$\delta_F=1-(1+\log\log 2)/\log 2$. With $\Sg(N)$ denoting the Goldbach singular series, we prove uniformly for $0\le h\le L/100$ that
\[
 A_{\sqrt N e^h}(N)=c_w\Sg(N)N+
 O_w\!\left(\Sg(N)N\,x^{\delta_F}\bigl(1+\log(1/x)\bigr)^{-3/2}\right),
 \qquad x=\frac{h+\ell}{L}.
\]
A second difference in $\log D$ produces a triangular weight. We bound the absolute first moment of the resulting divisor sum by combining an upper-bound sieve with Aquila's method for the translated supports of smooth divisor sums. We also give an independent weighted Plancherel proof with error factor $x^{3/2-\sqrt2}$. Both estimates yield an asymptotic formula for $h=o(L)$. For fixed $h/L>0$ neither relative error bound tends to zero.

The sharper error also holds in two complementary formulas for the weighted binary Goldbach count. A one-sided estimate for the signed M\"obius sum over cofactors remains open.
\end{abstract}

{\small\noindent\textit{MSC2020.} Primary 11P32; Secondary 11N25, 11N35, 11N37, 11N13.

\par}

\section{Introduction}

\subsection{The Divisor Sum}
We estimate the change in a logarithmically weighted divisor sum as its cutoff passes through $\sqrt N$. The main result, Theorem~\ref{thm:beyond}, gives a vanishing relative error for $D=\sqrt N e^h$ with $0\le h=o(\log N)$ for every sufficiently large even $N$. Its proof uses the triangular weight obtained by taking a second difference in $\log D$. The resulting formula for the Goldbach count leaves a signed sum uncontrolled, so the binary Goldbach conjecture remains open.

Throughout, $N$ is a large even integer, $L=\log N$ and $\ell=\log L$; all logarithms are natural. The letter $p$ denotes a prime, and $r$ denotes a prime in Euler products and sieve arguments. Fix a nonzero nonnegative weight $w\in C^\infty(\mathbb R)$ with compact support in $(1/3,1/2)$, and put $c_w=\int w$. In sums weighted by $w(p/N)$ we restrict $p$ to primes with $p/N\in\operatorname{supp}w$, and likewise for any auxiliary weight. Divisors and complementary divisors $k$ are positive integers. Let
\[
\Sg(N)=\prod_{r\mid N}\frac{r}{r-1}\prod_{r\nmid N}\Bigl(1-\frac1{(r-1)^2}\Bigr)
=2C_2\prod_{\substack{r\mid N\\ r>2}}\frac{r-1}{r-2},\qquad C_2=\prod_{r>2}\Bigl(1-\frac1{(r-1)^2}\Bigr),
\]
so that $2C_2\le\Sg(N)\ll\ell$. The weighted Goldbach count is
\[
R_w(N)=\sum_{\substack{p+q=N\\ p,q\ \mathrm{prime}}}(\log p)(\log q)\,w(p/N),
\]
and the localized form of the Hardy--Littlewood conjecture~\cite{HL} predicts $R_w(N)\sim c_w\Sg(N)N$.

For $m>1$ and every $D>0$ one has the identity $\sum_{d\mid m}\mu(d)\log(D/d)=\Lambda(m)$. We use the classical truncated von Mangoldt function, usually denoted by $\Lambda_D$ (see Goldston and Y{\i}ld{\i}r{\i}m~\cite[eq.~(1.1)]{GY}), in the form
\[
H_D(m)=\sum_{d\mid m}\mu(d)\,(\log(D/d))_+,\qquad x_+=\max(x,0),
\]
and
\[
A_D(N)=\sum_{p}(\log p)\,w(p/N)\,H_D(N-p).
\]
For singular series averages and Goldbach numbers in short intervals, see Friedlander and Goldston~\cite{FG}. Pan~\cite{Pan} split divisor sums at a cutoff below $\sqrt N$. Huang and Li~\cite[Sections~1 and~3]{HLi} discuss this decomposition and the contribution from large divisors. Here we study how the weighted truncated sum itself changes as the cutoff passes through $\sqrt N$.

For $D\ge N$ one has $H_D(N-p)=\Lambda(N-p)$ on the support of $w$, so $A_D(N)$ equals $R_w(N)$ up to the contribution $O(N^{1/2}L^2)$ of proper prime powers. For $N^{2/5}\le D\le N^{1/2}L^{-B}$ with $B=B(A)$ sufficiently large, Lemma~\ref{lem:low} gives $A_D(N)=c_w\Sg(N)N+O_{w,A}(NL^{-A})$ by the Bombieri--Vinogradov theorem. Our argument transfers this estimate past the square root by controlling the second difference.

\subsection{Results}
Put
\[
 \rho=\frac32-\sqrt2=0.085786\ldots,\qquad
 \delta_F=1-\frac{1+\log\log 2}{\log 2}=0.086071\ldots,
\]
and define
\[
 \Phi(x)=\frac{x^{\delta_F}}{(1+\log(1/x))^{3/2}}\quad (0<x\le1),
 \qquad x_u=\frac{u+\ell}{L}.
\]
The function $\Phi$ is increasing and $\Phi(x)=o(x^\rho)$ as $x\to0^+$.
For a bounded measurable function $g:\mathbb R\to\mathbb R$ define
\[
S_N(g)=\sum_p(\log p)\,w(p/N)\Bigl|\sum_{d\mid N-p}\mu(d)\,g\bigl(\log d-\tfrac L2\bigr)\Bigr| ,
\]
and write $\Var(g)$ for the pointwise total variation of $g$ on $\mathbb R$.

\begin{theorem}[Central divisors]\label{thm:central}
There is an absolute $N_0$ such that for every even $N\ge N_0$ and every measurable $g:\mathbb R\to\mathbb R$ with $\operatorname{supp}g\subset[-L/20,L/20]$, $\sup|g|\le1$ and $\Var(g)\le1$,
\[
S_N(g)\ll \|w\|_\infty \Sg(N)\,N\,L^{-\rho}.
\]
The implied constant is absolute and effectively computable.
\end{theorem}

\begin{theorem}[Beyond the square root]\label{thm:beyond}
There is a threshold $N'_0(w)\ge N_0$ such that uniformly for even $N\ge N'_0(w)$, $0\le h\le L/100$ and $D=N^{1/2}e^h$,
\[
 A_D(N)=c_w\Sg(N)N+O_w\bigl(\Sg(N)N\Phi(x_h)\bigr).
\]
In particular, for each fixed $0<\delta\le1/100$ and $N\ge N_1(w,\delta)$,
\[
 A_{N^{1/2+\delta}}(N)=c_w\Sg(N)N+O_w\bigl(\Sg(N)N\Phi(\delta)\bigr).
\]
\end{theorem}

The implied constant in the last estimate is independent of $\delta$. For fixed $\delta$ the bound gives no decay in $N$. Our use of the classical Bombieri--Vinogradov theorem leaves the threshold $N'_0(w)$ ineffective.

\begin{corollary}[Two complementary forms]\label{cor:forms}
Let $N\ge N'_0(w)$ be even, enlarging $N'_0(w)$ if necessary.
\begin{enumerate}[label=(\roman*)]
\item For $0\le h\le L/100$ and $D=N^{1/2}e^{h}$,
\[
R_w(N)=c_w\Sg(N)N-E_D(N)+O_w\bigl(\Sg(N)N\Phi(x_h)\bigr),
\]
where
\[
E_D(N)=\sum_p(\log p)\,w(p/N)\sum_{\substack{k\mid N-p\\ k<(N-p)/D}}\mu\Bigl(\frac{N-p}{k}\Bigr)\log\frac{N-p}{kD}.
\]
\item For $0\le H\le L/100$ and $K=N^{1/2}e^{-H}$,
\[
R_w(N)=c_w\Sg(N)N-T_K(N)+O_w\bigl(\Sg(N)N\Phi(x_H)\bigr),
\]
where
\[
T_K(N)=\sum_{k<K}\log\frac Kk\sum_{p\equiv N\ (\mathrm{mod}\ k)}(\log p)\,w(p/N)\,\mu\Bigl(\frac{N-p}{k}\Bigr).
\]
\end{enumerate}
\end{corollary}

In (i) the moduli satisfy $k<\sqrt N e^{-h}$. In (ii) the cutoff is independent of $p$. For every $H=o(L)$ the error in (ii) is $o(\Sg(N)N)$. For fixed $0<\alpha<1$, setting $H=L^\alpha$ gives
\[
 \Phi(x_H)\asymp_\alpha L^{-\delta_F(1-\alpha)}(1+\ell)^{-3/2}.
\]

The next theorem supplies the two estimates behind the improvement. Part (ii) controls the change in $A_D(N)$, and part (i) accounts for the change from a variable to a fixed cofactor cutoff.

\begin{theorem}[Central weights]\label{thm:sharp}
For every sufficiently large even $N$ the following estimates hold with absolute implied constants.
\begin{enumerate}[label=(\roman*)]
\item For real $g$ of bounded variation supported in $[-L/20,L/20]$,
\[
 S_N(g)\ll\|w\|_\infty\Sg(N)N\Var(g)\,\Phi(1/L).
\]
\item For $g(x)=(H-|x-c|)_+$ with $1\le H$ and $|c|+H\le L/20$,
\[
 S_N(g)\ll\|w\|_\infty\Sg(N)N\,\Phi(H/L).
\]
\end{enumerate}
\end{theorem}

Section~\ref{sec:proofs} retains the original proof of Theorem~\ref{thm:central} and of the estimates in Theorem~\ref{thm:beyond} and Corollary~\ref{cor:forms} with $x^\rho$ in place of $\Phi(x)$. Section~\ref{sec:refinement} proves Theorem~\ref{thm:sharp} and the stated refinements.

\subsection{What the Results Do Not Give}
Corollary~\ref{cor:forms} does not prove the binary Goldbach conjecture for large $N$, and no part of this note claims to. The sums $E_D(N)$ and $T_K(N)$ carry M\"obius weights on the cofactors $(N-p)/k$ and are therefore sensitive to the parity of the number of prime factors. For $H=o(L)$, an upper bound $T_K(N)\le(c_w-\eta)\Sg(N)N$ with $\eta>0$ fixed would give $R_w(N)\ge(\eta-o(1))\Sg(N)N$ for all sufficiently large even $N$. Even the $k=1$ term is difficult to estimate separately. Making it $o(N)$ would require
\[
 \sum_p(\log p)w(p/N)\mu(N-p)=o(N/L)
\]
since $\log K\asymp L$. The full sum may also exhibit cancellation between different $k$.
When $H=o(L)$ the contribution of the transition to the normalized error is $o(1)$. More precisely, Corollary~\ref{cor:forms}(ii) gives
\[
 \frac{R_w(N)}{\Sg(N)N}+\frac{T_K(N)}{\Sg(N)N}
 =c_w+O_w\bigl(\Phi(x_H)\bigr).
\]
Thus an upper bound on the second term is equivalent, up to the displayed error, to a lower bound on the first. The reformulation changes the shape of the sum and supplies no cancellation in $T_K$.

For comparison, Huang and Li~\cite[Theorem~1]{HLi} assume ordinary and M\"obius-twisted distribution hypotheses at levels $N^\theta L^{2A+8}$ and $N^{1-\theta}$, respectively, with $A>0$ and $0<\theta<1$ fixed. Under these hypotheses they state the equivalence
\[
 \sum_{n<N}\Lambda(n)\Lambda(N-n)\sim\Sg(N)N
 \quad\Longleftrightarrow\quad
 \sum_{n<N}\Lambda(n)\mu(N-n)=o(N).
\]
As Moya~\cite{Moya} points out, reversing the sums in~\cite[eq.~(18)]{HLi} requires the endpoint $n<N-\alpha k$, since $d>\alpha$ and $k=(N-n)/d$ give $k<(N-n)/\alpha$. Corollary~\ref{cor:forms}(i) retains the corresponding restriction $k<(N-p)/D$. In part (ii) we estimate the cost of changing the cutoff separately.

The cancellation estimate on the right concerns the full range. The localized estimate above for $k=1$ requires an extra logarithmic saving, which follows from the full twisted hypothesis alone. Indeed, write $F(y)=\sum_{n\le y}\Lambda(n)\mu(N-n)$ for $1\le y<N$. For large $N$ the prime number theorem gives $\prod_{r\le2L}r>N$, so there is a prime $r\le2L$ with $r\nmid N$. Then $r^2\le N^{1-\theta}$ and $N\bmod r^2$ is a reduced class. Every term of the twisted sum in this class vanishes because $r^2\mid N-n$. For this class the absolute discrepancy is $|F(y)|/\varphi(r^2)$. Hence the twisted hypothesis~\cite[arXiv version, p.~4]{HLi} gives, for every $B>0$,
\[
 \sup_{1\le y<N}|F(y)|\ll_{B,\theta}\varphi(r^2)NL^{-B}
 \ll_{B,\theta}NL^{2-B}.
\]
With $B>3$, partial summation against $w(n/N)$ gives $o(N/L)$ even after removing proper prime powers at a cost of $O_w(\sqrt N)$. The full sum $T_K$ involves the cofactor twist $\mu((N-p)/k)$ and allows cancellation across $k$. Our proofs use neither distribution hypothesis.

\subsection{Relation to Previous Work}
Write $M(n,R)=\sum_{d\mid n,\,d\le R}\mu(d)$. Erd\H{o}s and Hall~\cite[Theorem~1]{EH} showed that for fixed large $R$ the natural density of $n$ with $M(n,R)\ne0$ is
$\ll(\log R)^{-\gamma_0}$, where $\gamma_0=1-(e/2)\log 2=0.0579\ldots$. The Fourier analysis in their proof of Theorem~2 anticipates the product over primes in Section~\ref{sec:freq}. Dress, Iwaniec and Tenenbaum~\cite{DIT} studied the limiting second moment. Granville, Koukoulopoulos and Maynard~\cite[eq.~(1.4)]{GKM} obtained the support estimate
\[
 \#\{n\le x:M(n,R)\ne0\}\asymp
 \frac{x}{(\log R)^{\delta_F}(\log\log R)^{3/2}}
 \qquad (R\ge3,\ x\ge R^{5/2})
\]
and studied moments of smoothed divisor sums.

Let $\mathcal H(x,y,2y)$ count integers $n\le x$ having a divisor in $(y,2y]$. For $3\le y\le\sqrt x$, Ford~\cite[Corollary~2]{Ford} established
\[
 \mathcal H(x,y,2y)\asymp\frac{x}{(\log y)^{\delta_F}(\log\log y)^{3/2}}.
\]
For shifted primes $p-1\le x$, Ford~\cite[Theorem~6]{Ford} proved the corresponding upper bound. Koukoulopoulos~\cite[Theorem~1.7]{K} supplied the matching lower bound in this dyadic range, giving order $\mathcal H(x,y,2y)/\log x$. In the Goldbach problem, Lichtman~\cite{Lichtman} used estimates for primes in progressions with triply well-factorable weights to improve upper bounds. Huang and Li~\cite{HLi} derived a conditional result for large even integers from ordinary and twisted distribution hypotheses whose levels sum to more than one.

\paragraph{Sharp cutoffs.}
Aquila~\cite[Theorem~1]{Aquila} gives an upper bound for every even $N$, retaining $\Sg(N)$. The restriction on the prime factors of $N$ in the two-sided result of that preprint does not enter its upper bound. At moment order one, below the critical order $2\log(1/\log 2)/\log 2$, the estimate specializes to
\[
 \sum_{p<N}|M(N-p,R)|\ll
 \frac{\Sg(N)N}{L}\,\Phi(1/L)\qquad(N^{0.45}\le R\le N^{0.55}),
\]
since $\log(e\min(R,N/R))\asymp L$. The estimate also covers strict cutoffs. Subtracting two cutoffs gives the corresponding bound for interval indicators. Partial summation then gives Theorem~\ref{thm:sharp}(i). In Section~\ref{sec:refinement} we prove the estimate for central intervals directly and include the partial summation argument.

\paragraph{Dependence on the width.}
For a triangular weight $g(x)=(H-|x-c|)_+$ the variation is $2H$. The bound from part (i) is therefore proportional to $H\Phi(1/L)$. At $H=L^{1/2}$ this expression grows, whereas the bound $\Phi(H/L)$ in part (ii) tends to zero. The proof in Sections~\ref{sec:central}--\ref{sec:proofs} already gives the decay $(H/L)^\rho$ independently of Aquila's work.

\paragraph{Smooth profiles.}
In the first version of this paper, \href{https://hexagonmath.org/2612.04274v1}{Section~1.4} described how to deduce the stronger triangular estimate from bounds uniform in the translation and scale of a smooth profile. Aquila~\cite[Sections~2--3]{Aquila} treats these parameters before summing over scales. For the direct application of that argument the support condition matters. If $\log R=L/2+a$, $|a|\le L/20$ and $1\le U\le L/20$, put $\lambda=\log\min(R,N/R)=L/2-|a|$. A profile supported in $[-2,2]$ at radius $U$ has normalized half-width
\[
 \frac{2U}{\lambda}\le\frac29<\frac14 .
\]
It therefore fits in $[3/4,5/4]$ about the normalized cutoff at one. For $R>\sqrt N$ this uses the complementary squarefree divisor, as in~\cite[Section~3]{Aquila}. Indeed, for $m=N-p$ and squarefree $d\mid m$, putting $d'=\operatorname{rad}(m)/d$ gives
\[
 \log d-\log R=\lambda-\bigl(\log d'+\log(N/\operatorname{rad}(m))\bigr),
\]
where $\operatorname{rad}(m)$ is the product of the distinct prime factors of $m$. Since $\mu(d)=\mu(\operatorname{rad}(m))\mu(d')$, the extra sign is common to all terms.

Here we use the continuous integral obtained by sieving the cofactor in Section~\ref{sec:cofactor}. Translation invariance is then exact. We prove the needed first-moment bound using the support and Fourier arguments of~\cite[Sections~1--2]{Aquila}, including the counting estimate that supplies the factor $(1+\log(1/x))^{-3/2}$. The proof does not require a separate sharp-cutoff estimate on reflected primes.

\subsection{Plan}
Section~\ref{sec:inputs} collects the standard inputs. Section~\ref{sec:low} treats cutoffs below the square root. Sections~\ref{sec:central} and~\ref{sec:proofs} give the original weighted Plancherel argument. Section~\ref{sec:refinement} proves the refined estimates. Section~\ref{sec:numerics} presents a numerical consistency check, and Section~\ref{sec:open} states the remaining problem.

\subsection{Notation}
Implied constants may depend on $w$ unless stated otherwise; dependence on other parameters is indicated by subscripts. We write $\hat g(t)=\int_{\mathbb R}g(x)e^{-itx}\,dx$, so that Plancherel's identity reads $\int|\hat g|^2=2\pi\int|g|^2$. For $y\ge2$, an integer is \emph{$y$-smooth} if all its prime factors are at most $y$ and \emph{$y$-rough} if all its prime factors exceed $y$. Write $P^+(a)$ for the largest prime factor of $a>1$, with $P^+(1)=1$. We put
\[
\mathcal B(a)=\prod_{\substack{r\mid a\\ r>2}}\frac{r-1}{r-2}.
\]
In sums over $p$ we write $m=N-p$; on the support of $w(p/N)$ we have $N/2<m<2N/3$.

\section{Standard Inputs}\label{sec:inputs}

\begin{lemma}[Bombieri--Vinogradov]\label{lem:BV}
For every $A>0$ there is $B=B(A)\ge1$ such that, with $\theta(y;d,a)=\sum_{p\le y,\ p\equiv a\ (d)}\log p$,
\[
\sum_{d\le N^{1/2}L^{-B}}\ \max_{(a,d)=1}\ \sup_{0\le y\le N}\Bigl|\theta(y;d,a)-\frac{y}{\varphi(d)}\Bigr|\ll_A NL^{-A}.
\]
\end{lemma}
This is the Bombieri--Vinogradov theorem~\cite{Bombieri,Vinogradov,VinCorr}; see also Davenport~\cite[Chapter~28]{Davenport}. Restricting first to integral endpoints costs at most $1/\varphi(d)$ per modulus when passing back to real endpoints. Passing from the von Mangoldt sum $\psi$ to $\theta$ costs at most $\psi(N)-\theta(N)\ll\sqrt N$ per modulus, hence $O(NL^{-B})$ in total. We may increase $B$ to ensure $B\ge A$. The classical proof uses an ineffective estimate for small moduli.

\begin{lemma}[Upper-bound sieve]\label{lem:sieve}
Let $F(n)=n$ or $F(n)=n(c_1-c_2n)$ with integers $c_1,c_2$, and let $\nu(r)$ be the number of residues $n$ modulo $r$ with $r\mid F(n)$. Let $I$ be an interval of length $Y\ge 16$ and $2\le y\le Y^{1/4}$. If $\nu(r)<r$ for all primes $r<y$, then
\[
\#\{n\in I:\ (F(n),r)=1\ \text{for all primes }r<y\}\ll Y\prod_{r<y}\Bigl(1-\frac{\nu(r)}{r}\Bigr),
\]
with an absolute implied constant. If $\nu(r)=r$ for some prime $r<y$, the set on the left is empty.
\end{lemma}
For background see Halberstam and Richert~\cite{HR}. For a direct deduction from Tao and Ter\"av\"ainen~\cite[Lemma~3.2]{TT}, translate the integers of $I$ into $\{1,\ldots,\lfloor Y\rfloor+1\}$. Translation preserves the number of forbidden classes. Take $\omega(r)=\nu(r)$ for $r<y$ and zero otherwise. Unless every class is forbidden, the polynomial excludes at most two classes at each prime, so the implied constant is absolute.

\begin{lemma}[Rankin's bound]\label{lem:rankin}
Let $2\le z$, $Y\ge1$ and $0<\sigma<1$. The number of $m\le N$ whose $z$-smooth part exceeds $Y$ is at most $NY^{-\sigma}\prod_{r\le z}(1-r^{\sigma-1})^{-1}$.
\end{lemma}
\begin{proof}
If $s(m)$ denotes the $z$-smooth part of $m$, the count is at most
\[
\sum_{m\le N}\Bigl(\frac{s(m)}{Y}\Bigr)^{\sigma}\le Y^{-\sigma}\sum_{a\ z\text{-smooth}}a^{\sigma}\,\#\{m\le N:a\mid m\}\le NY^{-\sigma}\sum_{a\ z\text{-smooth}}a^{\sigma-1},
\]
and the last sum is the stated Euler product.
\end{proof}

\begin{lemma}[Prime sums]\label{lem:primes}
\begin{enumerate}[label=(\alph*)]
\item For $y\ge3$ we have
\[
 \sum_{r\le y}\frac1r=\log\log y+O(1),\quad
 \sum_{r\le y}\frac{\log r}r=\log y+O(1),\quad
 \prod_{2<r\le y}(1-2/r)\asymp(\log y)^{-2}.
\]
\item Uniformly for $|t|\le1$ and $1\le T\le Z$,
\[
\sum_{e^T<r\le e^Z}\frac{\cos(t\log r)}{r}=\int_T^Z\frac{\cos(tv)}{v}\,dv+O(1).
\]
\item Uniformly for $Z\ge2$ and $|t|\ge1$,
\[
\sum_{r\le e^Z}\frac{1-\cos(t\log r)}{r}\le\log Z+\log\log(2+|t|)+O(1).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is Mertens' theorem. For (b), apply partial summation with the prime number theorem $\pi(u)=\mathrm{li}(u)+O(ue^{-c\sqrt{\log u}})$; the remainder contributes $O(1)$ because the derivative of $\cos(t\log u)/u$ is $O(u^{-2})$ for $|t|\le1$, and the main term becomes the stated integral after the substitution $u=e^v$. For (c), write $\sigma=1/Z$. We have $\sum_{r\le e^Z}r^{-1-it}=\sum_r r^{-1-\sigma-it}+O(1)$, since $\sum_{r\le e^Z}(1-r^{-\sigma})/r\le\sum_{r\le e^Z}(\log r)/(Zr)=O(1)$ and $\sum_{r>e^Z}r^{-1-\sigma}=O(1)$ by (a). Indeed, on $e^{jZ}<r\le e^{(j+1)Z}$, $j\ge1$, the reciprocal prime sum is $O(1)$ and $r^{-\sigma}\le e^{-j}$. Moreover $\sum_r r^{-1-\sigma-it}=\log\zeta(1+\sigma+it)+O(1)$. Taking real parts, the left side of (c) equals $\log Z-\log|\zeta(1+\sigma+it)|+O(1)$, and the classical bound $|\zeta(1+\sigma+it)|^{-1}\ll\log(2+|t|)$ for $\sigma\ge0$, $|t|\ge1$ of Titchmarsh~\cite[Chapter~III, (3.11.8)]{Tit} completes the proof. For bounded $|t|\ge1$ and $0\le\sigma\le1$, compactness and nonvanishing on $\operatorname{Re}s\ge1$ away from the pole suffice. For $\sigma\ge1$ use absolute convergence.
\end{proof}

\begin{lemma}[M\"obius sums]\label{lem:mobius}
For every $A>0$ and $x\ge2$,
\[
\sum_{j\le x}\frac{\mu(j)}{j}\ll_A(\log x)^{-A},\qquad
\sum_{j\le x}\frac{\mu(j)}{j}\log\frac xj=1+O_A\bigl((\log x)^{-A}\bigr).
\]
\end{lemma}
\begin{proof}
The classical zero-free region gives $M_0(x)=\sum_{j\le x}\mu(j)\ll_A x(\log x)^{-A-1}$ by Montgomery and Vaughan~\cite[Chapter~6]{MV}. Partial summation gives convergence of $\sum_{j\ge1}\mu(j)/j$ with tail $O_A((\log x)^{-A})$. Its sum is zero by Abel's theorem, since $1/\zeta(1+s)\to0$ as $s\to0^+$. This proves the first bound. For the second, put $M_1(u)=\sum_{j\le u}\mu(j)/j$. Then $\sum_{j\le x}\mu(j)j^{-1}\log(x/j)=\int_1^x M_1(u)\,du/u$. The integral $\int_1^\infty M_1(u)\,du/u$ converges absolutely by the first bound applied with $A+1$ in place of $A$, and its value is $\lim_{s\to0^+}1/(s\zeta(1+s))=1$, because $\int_1^\infty M_1(u)u^{-1-s}\,du=1/(s\zeta(1+s))$ for $s>0$. The tail $\int_x^\infty M_1(u)\,du/u$ is $O_A((\log x)^{-A})$.
\end{proof}

\section{Cutoffs Below the Square Root}\label{sec:low}

\begin{lemma}\label{lem:low}
Let $\tilde w\in C^1(\mathbb R)$ have support in $(1/3,1/2)$ and fix $A>0$. There is $B=B(A)\ge1$ such that, uniformly for $N^{2/5}\le X\le N^{1/2}L^{-B}$,
\begin{align}
\sum_p(\log p)\,\tilde w(p/N)\sum_{\substack{d\mid N-p\\ d\le X}}\mu(d)\log\frac Xd&=c_{\tilde w}\Sg(N)N+O_{\tilde w,A}(NL^{-A}),\label{eq:low1}\\
\sum_p(\log p)\,\tilde w(p/N)\sum_{\substack{d\mid N-p\\ d\le X}}\mu(d)&=O_{\tilde w,A}(NL^{-A}),\label{eq:low0}
\end{align}
where $c_{\tilde w}=\int\tilde w$.
\end{lemma}

\begin{proof}
We prove \eqref{eq:low1}; \eqref{eq:low0} is identical, with the weight $\log(X/d)$ replaced by $1$ and the second statement of Lemma~\ref{lem:mobius} replaced by the first. Interchanging sums, the left side of \eqref{eq:low1} is $\sum_{d\le X}\mu(d)\log(X/d)\,\theta_{\tilde w}(d)$ with $\theta_{\tilde w}(d)=\sum_{p\equiv N\ (d)}(\log p)\tilde w(p/N)$. If $(d,N)>1$, a prime $r$ dividing $(d,N)$ divides every $p\equiv N\pmod d$, so $p=r\le X<N/3$, and $\theta_{\tilde w}(d)=0$. If $(d,N)=1$, write $E(y)=\theta(y;d,N)-y/\varphi(d)$. Then
\[
\theta_{\tilde w}(d)=\int\tilde w(y/N)\,d\theta(y;d,N)=\frac{c_{\tilde w}N}{\varphi(d)}-\frac1N\int E(y)\,\tilde w'(y/N)\,dy,
\]
so $|\theta_{\tilde w}(d)-c_{\tilde w}N/\varphi(d)|\le\|\tilde w'\|_1\sup_{0\le y\le N}|E(y)|$. Since $\log(X/d)\le L$, Lemma~\ref{lem:BV} with $A+1$ in place of $A$ bounds the total error by $O_{\tilde w,A}(NL^{-A})$, and the left side of \eqref{eq:low1} equals
\[
c_{\tilde w}N\sum_{\substack{d\le X\\(d,N)=1}}\frac{\mu(d)}{\varphi(d)}\log\frac Xd+O_{\tilde w,A}(NL^{-A}).
\]

For $\operatorname{Re}s>0$,
\[
\sum_{(d,N)=1}\frac{\mu(d)}{\varphi(d)d^{s}}=\prod_{r\nmid N}\Bigl(1-\frac{r^{-s}}{r-1}\Bigr)=\frac{G_N(s)}{\zeta(1+s)},
\qquad
G_N(s)=\prod_{r\mid N}\bigl(1-r^{-1-s}\bigr)^{-1}\prod_{r\nmid N}\frac{1-r^{-s}/(r-1)}{1-r^{-1-s}} .
\]
Write $G_N(s)=\sum_n g_N(n)n^{-s}$. For $r\nmid N$ the local factor equals $1-\sum_{k\ge1}r^{-k}(r-1)^{-1}r^{-ks}$, and for $r\mid N$ it equals $\sum_{k\ge0}r^{-k}r^{-ks}$. Hence $\sum_n|g_N(n)|\le\prod_{r\nmid N}(1+(r-1)^{-2})\prod_{r\mid N}r/(r-1)\ll\ell$, and
\[
\sum_n|g_N(n)|n^{1/4}\le\prod_{r\nmid N}\Bigl(1+\frac{1}{(r-1)(r^{3/4}-1)}\Bigr)\prod_{r\mid N}\frac{1}{1-r^{-3/4}}\le\exp\Bigl(O(1)+O\Bigl(\sum_{r\mid N}r^{-3/4}\Bigr)\Bigr)=N^{o(1)},
\]
since the prime number theorem gives $\prod_{r\le 2L}r>N$ for large $N$, so comparison with the smallest primes yields $\sum_{r\mid N}r^{-3/4}\le\sum_{r\le 2L}r^{-3/4}\ll L^{1/4}$. Evaluating at $s=0$ gives $G_N(0)=\prod_{r\mid N}r/(r-1)\prod_{r\nmid N}(1-(r-1)^{-2})=\Sg(N)$.

By Dirichlet convolution,
\[
\sum_{\substack{d\le X\\(d,N)=1}}\frac{\mu(d)}{\varphi(d)}\log\frac Xd=\sum_n g_N(n)\sum_{j\le X/n}\frac{\mu(j)}{j}\log\frac{X}{nj}.
\]
For $n\le\sqrt X$ the inner sum is $1+O_A(L^{-A})$ by Lemma~\ref{lem:mobius}; for $n>\sqrt X$ it is $O(L^2)$ trivially. Since $\sum_{n>\sqrt X}|g_N(n)|\le X^{-1/8}N^{o(1)}\le N^{-1/21}$, the double sum equals $\Sg(N)+O_A(\ell L^{-A})+O(N^{-1/22})$. Replacing $A$ by $A+1$ proves \eqref{eq:low1}.
\end{proof}

\section{The Main Estimate}\label{sec:central}

For $Z\ge1$ let $\T_Z=\{2^k:k\in\mathbb Z_{\ge0},\ 2^k\le Z\}$, and for compactly supported real functions $g$ of bounded variation define
\[
\M_Z(g)=\Bigl(\int_{|t|\le1/Z}|\hat g|^2\Bigr)^{1/2}+\sum_{T\in\T_Z}\Bigl(\frac ZT\Bigr)^{\sqrt2}\Bigl(\int_{\frac1{2T}<|t|\le\frac1T}|\hat g|^2\Bigr)^{1/2}+Z^{\sqrt2}\Bigl(\int_{|t|>1}|\hat g(t)|^2\log^{\sqrt2}(2+|t|)\,dt\Bigr)^{1/2}.
\]
Let $Z_j=2^{-j}L/500$ and $s_j=L/Z_j=500\cdot2^{j}$ for $j\ge0$, and let $J$ be the least $j$ with $Z_j\le L/(10^4\ell)$. The indices $j$ are integers. By minimality, $L/(2\cdot10^4\ell)<Z_J\le L/(10^4\ell)$ for large $N$, so all scales used below have $Z_j\ge8$.

\begin{proposition}\label{prop:main}
For every even $N\ge N_0$ and every bounded measurable $g:\mathbb R\to\mathbb R$ of bounded variation with $\operatorname{supp}g\subset[-L/20,L/20]$,
\[
S_N(g)\ll \|w\|_\infty\biggl(\Sg(N)N\sum_{j=0}^{J-1}s_j^{3}e^{-s_j/40}L^{-3/2}\M_{Z_j}(g)+NL^{-5}\bigl(\sup|g|+\Var(g)\bigr)\biggr),
\]
with an absolute, effectively computable implied constant.
\end{proposition}

To prove the proposition, we normalize $\|w\|_\infty=1$ by homogeneity. Throughout this section, $G_a(x)=\sum_{d\mid a}\mu(d)g(\log d-x)$ for positive integers $a$.

\subsection{Discarded Integers}\label{sec:discard}
For each $m=N-p$ on the support,
\[
\Bigl|\sum_{d\mid m}\mu(d)g(\log d-\tfrac L2)\Bigr|\le\tau(m)\sup|g|,
\]
so a set $\mathcal E$ of integers $m\le N$ contributes to $S_N(g)$ at most
\[
\|w\|_\infty L\sup|g|\,(\#\mathcal E)^{1/2}\Bigl(\sum_{m\le N}\tau(m)^2\Bigr)^{1/2}\ll L^{5/2}N^{1/2}(\#\mathcal E)^{1/2}\sup|g| .
\]
Here $\tau(n)^2\le d_4(n)$ by comparison at prime powers, where $d_4$ counts ordered factorizations into four positive integers. Summing first over the fourth factor gives $\sum_{n\le N}d_4(n)\le N(1+L)^3$. We discard the following two sets.
\begin{enumerate}[label=(D\arabic*)]
\item the $m$ divisible by $r^{\nu}$ with $r\le N^{1/1000}$ and $r^{\nu}>N^{1/20}$. Taking for each such $r$ the least such power, their number is at most $\sum_{r\le N^{1/1000}}(N^{1-1/20}+1)\le N^{0.952}$;
\item the $m$ whose $e^{Z_J}$-smooth part exceeds $N^{1/20}$. By Lemma~\ref{lem:rankin} with $\sigma=1/Z_J$, their number is at most $Ne^{-L/(20Z_J)}\prod_{r\le e^{Z_J}}(1-r^{1/Z_J-1})^{-1}\ll NL^{-500}Z_J\le NL^{-499}$, since $L/(20Z_J)\ge500\ell$. Indeed, putting $x_r=r^{-1+1/Z_J}$, we have
\[
 \sum_{r\le e^{Z_J}}-\log(1-x_r)
 =\sum_{r\le e^{Z_J}} x_r+O\Bigl(\sum_{n\ge2}n^{-7/4}\Bigr)
 =\log Z_J+O(1)
\]
by $Z_J\ge8$, Lemma~\ref{lem:primes}(a) and $r^{1/Z_J}-1\le e(\log r)/Z_J$.
\end{enumerate}
Both sets contribute $O(NL^{-10}\sup|g|)$.

\subsection{Choice of Scale}
Let $m$ survive (D1) and (D2). If the part of $m$ composed of primes at most $e^{Z_0/2}=N^{1/1000}$ is at most $N^{1/20}$, take it as $a$ and assign $m$ to scale $j=0$. Otherwise multiply together the full prime-power factors of $m$ in increasing order of their primes until the product first exceeds $N^{1/20}$; call this product $a$ and let $r_*$ be its largest prime. By (D2) we have $r_*>e^{Z_J}$, and $r_*\le N^{1/1000}=e^{Z_1}$; hence $r_*\in(e^{Z_j/2},e^{Z_j}]$ for some $1\le j\le J-1$, and $m$ is assigned to this scale. By (D1) the last factor is at most $N^{1/20}$, so $a\le N^{1/10}$.

At scale $j$ write $Z=Z_j$, $s=s_j$, $z=e^{Z}$ and $m=ab$. In both cases
\[
(a,b)=1,\qquad a\le N^{1/10},\qquad P^+(a)\le z,\qquad b\ \text{is}\ \sqrt z\text{-rough},
\]
and $a>N^{1/20}$ if $j\ge1$. Let $\A_j$ be the set of all integers $a$ with $a\le N^{1/10}$, $P^+(a)\le z$, and $a>N^{1/20}$ when $j\ge1$.

\subsection{Sieving the Cofactor}\label{sec:cofactor}
Fix $j$ and $a\in\A_j$. Every divisor of $m=ab$ is $du$ with $d\mid a$, $u\mid b$, and $g(\log(du)-L/2)=g(\log d-x)$ with $x=L/2-\log u$. Hence
\[
\Bigl|\sum_{d'\mid m}\mu(d')g(\log d'-\tfrac L2)\Bigr|\le\sum_{u\mid b}\bigl|G_a(\tfrac L2-\log u)\bigr|.
\]
Since $G_a(x)\ne0$ forces $x\in[-L/20,\log a+L/20]$, only $u\in[N^{0.35},N^{0.55}]$ occur, and then $V:=N/(au)\ge N^{0.35}$. Write $b=uv$. For fixed $a$ and $u$, the number of $v$ for which $v$ is $\sqrt z$-rough and $N-auv$ is a prime in $(N/3,N/2)$ is at most the number of $v$ in an interval of length $V/6$ with $(v(N-auv),r)=1$ for all primes $r<\sqrt z$. Here $\sqrt z\le N^{1/1000}\le(V/6)^{1/4}$ for large $N$. In Lemma~\ref{lem:sieve} with $F(v)=v(N-auv)$, we have $\nu(r)=2$ for $r\nmid auN$, $\nu(r)=1$ if $r$ divides exactly one of $au$ and $N$, and $\nu(r)=r$ if $r\mid(au,N)$. Since $u$ is $\sqrt z$-rough, for $r<\sqrt z$ the condition $r\mid au$ is equivalent to $r\mid a$. Lemma~\ref{lem:sieve} and Lemma~\ref{lem:primes}(a) give the bound
\[
\ll V\cdot\frac12\prod_{2<r<\sqrt z}\Bigl(1-\frac2r\Bigr)\prod_{\substack{2<r<\sqrt z\\ r\mid aN}}\frac{r-1}{r-2}\ll\frac{N}{au}\,\Sg(N)\,\mathcal B(a)\,Z^{-2}.
\]
(If $a$ is even the count is zero.) Since $\log p\le L$, the contribution of the $m$ assigned to $(j,a)$ is
\[
\ll L\,\Sg(N)\,\frac{N \mathcal B(a)}{aZ^2}\sum_{u\ \sqrt z\text{-rough}}\frac1u\bigl|G_a(\tfrac L2-\log u)\bigr|.
\]
Partition the $x$-axis into cells $[x_i,x_i+\Delta)$ with $\Delta=L^{-12}$. Consider only cells meeting $\operatorname{supp} G_a$. Put $U_i=\sqrt N e^{-x_i}$. In such a cell $U_i\ge N^{0.35}$, and the corresponding $u$ lie in $(U_i e^{-\Delta},U_i]$, of length at least $\Delta U_i/2\ge N^{0.34}$ for large $N$. Thus $\sqrt z\le N^{1/1000}$ again satisfies the hypothesis of Lemma~\ref{lem:sieve} with $F(u)=u$, showing that the sum of $1/u$ over the $\sqrt z$-rough $u$ there is $\ll\Delta/Z$. On each cell $|G_a|$ is at most its infimum plus its oscillation. The sum of the infima times $\Delta$ is at most $\|G_a\|_1$. The sum of the oscillations is at most $\Var(G_a)$ by concatenating ordered pairs of sample points from successive cells and taking suprema. Summing over cells, and using $\Var(G_a)\le\tau(a)\Var(g)$,
\[
\sum_{u\ \sqrt z\text{-rough}}\frac1u\bigl|G_a(\tfrac L2-\log u)\bigr|\ll Z^{-1}\bigl(\|G_a\|_1+\Delta\,\tau(a)\Var(g)\bigr).
\]
Summing over $a\in\A_j$, the scale-$j$ contribution to $S_N(g)$ is
\begin{equation}\label{eq:scale}
\ll L\,\Sg(N)\,N Z^{-3}\Bigl(\sum_{a\in\A_j}\frac{\mathcal B(a)}{a}\|G_a\|_1+\Delta\Var(g)\sum_{P^+(a)\le z}\frac{\mathcal B(a)\tau(a)}{a}\Bigr).
\end{equation}
The last sum is an Euler product with local factors $1+2/r+O(r^{-2})$, hence $\ll Z^2$, and the mesh term is $O(\Sg(N)NL^{-11}\Var(g))=O(NL^{-10}\Var(g))$.

\subsection{The Frequency Estimate}\label{sec:freq}
Each $G_a$ with $a\in\A_j$ is supported in $[-L/20,\log a+L/20]$, an interval of length at most $L/4$. By Cauchy--Schwarz and Plancherel, $\|G_a\|_1\le(L/4)^{1/2}(2\pi)^{-1/2}\|\hat G_a\|_2$, and
\[
|\hat G_a(t)|=|\hat g(t)|\prod_{r\mid a}|1-r^{it}|,
\]
because $\hat G_a(t)=\hat g(-t)\sum_{d\mid a}\mu(d)d^{-it}$ and $|\hat g(-t)|=|\hat g(t)|$ for real $g$. Cover $\mathbb R$ by the bands $I_0=\{|t|\le1/Z\}$, $I_T=\{1/(2T)<|t|\le1/T\}$ for $T\in\T_Z$, and $I_\infty=\{|t|>1\}$; then $\|\hat G_a\|_2\le\sum_I\|\hat G_a\mathbf 1_I\|_2$.

Fix a band $I$ and positive numbers $y_r$ for $r\le z$, and put $Y(a)=\prod_{r\mid a}y_r$. By Cauchy--Schwarz,
\begin{equation}\label{eq:CS}
\sum_{a\in\A_j}\frac{\mathcal B(a)}a\|\hat G_a\mathbf 1_I\|_2\le\Bigl(\sum_{a\in\A_j}\frac{\mathcal B(a)^2}{aY(a)}\Bigr)^{1/2}\Bigl(\int_I|\hat g(t)|^2Q(t)\,dt\Bigr)^{1/2},
\quad
Q(t)=\prod_{r\le z}\Bigl(1+\frac{y_r|1-r^{it}|^2}{r-1}\Bigr),
\end{equation}
where in the second factor we enlarged the sum to all $z$-smooth $a$ and used $\sum_{k\ge1}r^{-k}=1/(r-1)$. For $j\ge1$ we have $a>N^{1/20}$ on $\A_j$; inserting the factor $(a/N^{1/20})^{1/Z}\ge1$ and extending to all $z$-smooth $a$,
\[
\sum_{a\in\A_j}\frac{\mathcal B(a)^2}{aY(a)}\le e^{-s/20}P,\qquad P=\prod_{r\le z}\Bigl(1+\frac{\mathcal B(r)^2}{y_r(r^{1-1/Z}-1)}\Bigr).
\]
For $j=0$ the same bound holds without the factor $e^{-s/20}$, which is then the constant $e^{-25}$ and can be inserted at the cost of a factor $e^{25}$, or $e^{25/2}$ after taking the square root.

\begin{lemma}\label{lem:euler}
Assume $Z\ge 8$ and $y_r\ge1/\sqrt2$ for all $r$. Then $\log P\le\sum_{r\le z}1/(y_r(r-1))+O(1)$. Moreover, with absolute implied constants:
\begin{enumerate}[label=(\alph*)]
\item if $T\in\T_Z$, $y_r=T/\log r$ for $\log r\le T$ and $y_r=1/\sqrt2$ otherwise, then $P\ll(Z/T)^{\sqrt2}$ and $Q(t)\ll(Z/T)^{\sqrt2}$ for $1/(2T)<|t|\le1/T$;
\item if $y_r=Z/\log r$ for all $r\le z$, then $P\ll1$ and $Q(t)\ll1$ for $|t|\le1/Z$;
\item if $y_r=1/\sqrt2$ for all $r\le z$, then $P\ll Z^{\sqrt2}$ and $Q(t)\ll Z^{\sqrt2}\log^{\sqrt2}(2+|t|)$ for $|t|\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $\mathcal B(r)^2=1+O(1/r)$, and $r^{1-1/Z}-1=(r-1)-r(1-r^{-1/Z})\ge(r-1)-r(\log r)/Z$. For $\log r\le Z/4$ this gives $(r^{1-1/Z}-1)^{-1}\le(r-1)^{-1}+8(\log r)/(Zr)$. For $Z/4<\log r\le Z$ we use $r^{-1/Z}\ge e^{-1}$, so $(r^{1-1/Z}-1)^{-1}\le 2e/r$, and $\sum_{e^{Z/4}<r\le e^Z}1/r=O(1)$. Since $y_r\ge1/\sqrt2$, the first claim follows from $\log(1+x)\le x$ and Lemma~\ref{lem:primes}(a).

(a) We extend Lemma~\ref{lem:primes}(a) to $e\le y<3$ by adjusting absolute constants. Using $1/(r-1)=1/r+O(r^{-2})$, the primes with $\log r\le T$ contribute $\sum_{\log r\le T}(\log r)/(T(r-1))=O(1)$ to the upper bound for $\log P$, and the others contribute $\sqrt2\sum_{e^T<r\le e^Z}1/(r-1)=\sqrt2\log(Z/T)+O(1)$. For $Q$, if $\log r\le T$ then $|1-r^{it}|\le|t|\log r\le(\log r)/T$, and the contribution to $\log Q$ is again $O(1)$. The other primes contribute at most
\[
\sqrt2\sum_{e^T<r\le e^Z}\frac{1-\cos(t\log r)}{r-1}=\sqrt2\log\frac ZT-\sqrt2\int_T^Z\frac{\cos(tv)}{v}\,dv+O(1)
\]
by Lemma~\ref{lem:primes}(a),(b) and $1/(r-1)=1/r+O(r^{-2})$. The integral equals $\int_{|t|T}^{|t|Z}(\cos u/u)\,du$, which is bounded because $|t|T\ge1/2$ (integrate by parts).

(b) Here $y_r\ge1$, and $\sum_{r\le z}(\log r)/(Z(r-1))=O(1)$ gives $P\ll1$. Since $|1-r^{it}|\le(\log r)/Z$ for $|t|\le1/Z$, also $\log Q\le\sum_{r\le z}(\log r)/(Z(r-1))=O(1)$.

(c) We have $\log P\le\sqrt2\log Z+O(1)$, and $\log Q\le\sqrt2\sum_{r\le z}(1-\cos(t\log r))/(r-1)\le\sqrt2\log Z+\sqrt2\log\log(2+|t|)+O(1)$ by Lemma~\ref{lem:primes}(c) and $1/(r-1)=1/r+O(r^{-2})$.
\end{proof}

Applying \eqref{eq:CS} with the weights of Lemma~\ref{lem:euler}(a) on each $I_T$, (b) on $I_0$ and (c) on $I_\infty$, and summing over the bands,
\[
\sum_{a\in\A_j}\frac{\mathcal B(a)}a\|\hat G_a\|_2\ll e^{-s/40}\M_Z(g),\qquad\text{hence}\qquad\sum_{a\in\A_j}\frac{\mathcal B(a)}a\|G_a\|_1\ll L^{1/2}e^{-s/40}\M_Z(g).
\]
Inserting this into \eqref{eq:scale}, the scale-$j$ contribution is
\[
\ll\Sg(N)NL^{3/2}Z_j^{-3}e^{-s_j/40}\M_{Z_j}(g)+NL^{-10}\Var(g)=\Sg(N)Ns_j^3e^{-s_j/40}L^{-3/2}\M_{Z_j}(g)+NL^{-10}\Var(g).
\]
Summing over the $J\ll\log\ell$ scales and adding the discarded integers proves Proposition~\ref{prop:main}.

\section{The Original Estimates}\label{sec:proofs}

We give the independent proof with exponent $\rho$. In this section the transition and complementary formulas are proved with $x^\rho$ in place of $\Phi(x)$. The algebraic identities will be used again in Section~\ref{sec:strongproof}.

\begin{lemma}\label{lem:kernels}
Let $Z\ge1$.
\begin{enumerate}[label=(\alph*),beginpenalty=10000,midpenalty=10000]
\item If $\operatorname{supp}g\subset[-L/20,L/20]$, $\sup|g|\le1$ and $\Var(g)\le1$, then $\M_Z(g)\ll Z^{\sqrt2}+L^{1/2}$.
\item If $1\le H\le L$, $c\in\mathbb R$ and $g(x)=(H-|x-c|)_+$, then $\M_Z(g)\ll Z^{\sqrt2}H^{\rho}+H^{3/2}$.
\end{enumerate}
The implied constants are absolute.
\end{lemma}

\begin{proof}
(a) The distributional derivative of $g$ has total variation at most $\Var(g)$. Thus, by integration by parts, $|\hat g(t)|\le\Var(g)/|t|\le1/|t|$ for $t\ne0$. By Plancherel, the first term of $\M_Z(g)$ is at most $(2\pi\|g\|_2^2)^{1/2}\le(2\pi L/10)^{1/2}$. On $I_T$ we have $|\hat g|\le2T$ and $|I_T|=1/T$, so the band term is at most $(Z/T)^{\sqrt2}\,2T^{1/2}$, and $\sum_{T\in\T_Z}T^{1/2-\sqrt2}\ll1$. Finally $\int_{|t|>1}t^{-2}\log^{\sqrt2}(2+|t|)\,dt\ll1$.

(b) Here $|\hat g(t)|=2(1-\cos Ht)/t^2\le\min(H^2,4/t^2)$ and $\|g\|_2^2=2H^3/3$. The first term is $\ll H^{3/2}$. On $I_T$, $|\hat g|\le\min(H^2,16T^2)$, so the band terms sum to at most
\[
16Z^{\sqrt2}\Bigl(\sum_{T\le H}T^{3/2-\sqrt2}+H^2\sum_{T>H}T^{-1/2-\sqrt2}\Bigr)\ll Z^{\sqrt2}H^{\rho},
\]
since both geometric sums over powers of $2$ are dominated by their terms nearest to $H$. The last term is $\ll Z^{\sqrt2}$, because $|\hat g|^2\le16t^{-4}$ for $|t|>1$, and $Z^{\sqrt2}\le Z^{\sqrt2}H^{\rho}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:central}]
By Proposition~\ref{prop:main} and Lemma~\ref{lem:kernels}(a),
\[
S_N(g)\ll\Sg(N)N\sum_{j\ge0}s_j^3e^{-s_j/40}L^{-3/2}\bigl(Z_j^{\sqrt2}+L^{1/2}\bigr)+NL^{-5}.
\]
Since $L^{-3/2}Z_j^{\sqrt2}=s_j^{-\sqrt2}L^{-\rho}$, the sum is $\ll L^{-\rho}\sum_j s_j^{3}e^{-s_j/40}\ll L^{-\rho}$, and $NL^{-5}\le\Sg(N)NL^{-\rho}$. In this estimate we have normalized $\|w\|_\infty=1$ and restore the factor $\|w\|_\infty$ by homogeneity. Both Proposition~\ref{prop:main} and Lemma~\ref{lem:kernels} have effective constants.
\end{proof}

\begin{proof}[Original transition estimate with error factor $x_h^\rho$]
Fix $A=6$ and $B=B(6)$ as in Lemma~\ref{lem:low}. Put $D_0=N^{1/2}L^{-B}$, $H=h+B\ell$ and $D_-=D_0e^{-H}$, so that $D=D_0e^{H}$ and $D_-\ge N^{1/2-1/100}L^{-2B}\ge N^{2/5}$. With $F_H(x)=(H-|x|)_+$, the second difference of the function $v\mapsto(v-\log d)_+$ at $v=\log D_0$ gives the exact identity
\[
H_D(m)-2H_{D_0}(m)+H_{D_-}(m)=\sum_{d\mid m}\mu(d)F_H(\log(d/D_0)).
\]
Applying \eqref{eq:low1} at $X=D_0$ and $X=D_-$,
\[
A_D(N)=c_w\Sg(N)N+O_w(NL^{-6})+O\bigl(S_N(g)\bigr),\qquad g(y)=F_H(y+B\ell),
\]
because $\log(d/D_0)=\log d-L/2+B\ell$. The function $g$ is supported in $[-h-2B\ell,h]\subset[-L/20,L/20]$ for $N\ge N'_0(w)$, with $\sup|g|=H$ and $\Var(g)=2H$. Proposition~\ref{prop:main} and Lemma~\ref{lem:kernels}(b) give
\[
\begin{split}
S_N(g)&\ll\Sg(N)N\sum_{j\ge0}s_j^3e^{-s_j/40}L^{-3/2}\bigl(Z_j^{\sqrt2}H^{\rho}+H^{3/2}\bigr)+NL^{-4}\\
&\ll\Sg(N)N\Bigl(\frac HL\Bigr)^{\rho},
\end{split}
\]
using $L^{-3/2}Z_j^{\sqrt2}H^{\rho}=s_j^{-\sqrt2}(H/L)^{\rho}$, $L^{-3/2}H^{3/2}=(H/L)^{3/2}\le(H/L)^{\rho}$, $\sum_j s_j^3e^{-s_j/40}\ll1$, and $NL^{-4}\le\Sg(N)N(H/L)^{\rho}$ since $H\ge1$. Since $H\ll h+\ell$, the original estimate follows. For $D=N^{1/2+\delta}$ take $h=\delta L$, and note $(h+\ell)/L\le2\delta$ once $\ell\le\delta L$.
\end{proof}

\begin{proof}[Original proof of the complementary formulas]
(i) For $m>1$ we have $\Lambda(m)=\sum_{d\mid m}\mu(d)\log(D/d)$, and therefore
\[
H_D(m)=\Lambda(m)+\sum_{\substack{d\mid m\\ d>D}}\mu(d)\log\frac dD .
\] Writing $d=m/k$, the condition $d>D$ becomes $k<m/D$ and $\log(d/D)=\log(m/(kD))$. Summing against $(\log p)w(p/N)$ gives $A_D(N)=\sum_p(\log p)w(p/N)\Lambda(N-p)+E_D(N)$. The proper prime powers $N-p=q^{\nu}$, $\nu\ge2$, contribute $O(N^{1/2}L^2)$, so $A_D(N)=R_w(N)+E_D(N)+O(N^{1/2}L^2)$, and the preceding transition estimate gives (i) with error factor $x_h^\rho$.

(ii) For $m>1$ and $X=m/K$, splitting $\Lambda(m)=\sum_{d\mid m}\mu(d)\log(X/d)$ at $d=X$ and writing $d=m/k$ in the upper part gives
\[
\Lambda(m)=H_{m/K}(m)-\sum_{\substack{k\mid m\\ k<K}}\mu(m/k)\log\frac Kk .
\]
Put $D=\sqrt N e^H=N/K$, $D_0=\sqrt N L^{-B}$ with $B=B(6)$ from Lemma~\ref{lem:low}, and $\lambda_p=\log(1-p/N)$. Then $m/K=De^{\lambda_p}$ and $-\log 2<\lambda_p<0$ on the support of $w$. The splitting identity gives
\[
 R_w(N)=A_D(N)-T_K(N)+\mathcal E+O(N^{1/2}L^2),
\quad
 \mathcal E=\sum_p(\log p)w(p/N)\bigl(H_{m/K}(m)-H_D(m)\bigr).
\]
For large $N$ we have $D_0<D/2$. Integrating the piecewise constant derivative of $u\mapsto H_{e^u}(m)$, we obtain
\[
 H_{m/K}(m)-H_D(m)
 =\lambda_p\sum_{\substack{d\mid m\\d\le D_0}}\mu(d)
 -\int_{\log D+\lambda_p}^{\log D}
 \sum_{\substack{d\mid m\\ D_0<d\le e^u}}\mu(d)\,du .
\]
The first term contributes $O_w(NL^{-6})$ to $\mathcal E$ by \eqref{eq:low0} with weight $w(t)\log(1-t)$, extended by zero outside the support. For the integral, take absolute values inside and enlarge the integration interval to $[\log D-\log 2,\log D]$. Since $w\ge0$, interchanging summation and integration now gives
\[
 |\mathcal E|\ll_w NL^{-6}+
 \int_{\log D-\log 2}^{\log D} S_N(g_u)\,du,
 \qquad g_u=\mathbf 1_{(-B\ell,\,u-L/2]}.
\]
Throughout this interval $g_u/2$ has variation at most one and support in $[-L/20,L/20]$ for large $N$. Theorem~\ref{thm:central} and the fixed integration length $\log 2$ imply
\[
 \mathcal E\ll_w \Sg(N)N L^{-\rho}.
\]
Applying the preceding transition estimate to $A_D(N)$ with $h=H$ proves (ii) with error factor $x_H^\rho$, since $H+\ell\ge1$ for large $N$.
\end{proof}

\begin{remark}\label{rem:weights}
On the primes with $\log r>T$, a fixed weight $y_r=y>0$ gives the upper bounds $P^{1/2}\ll_y (Z/T)^{1/(2y)}$ and $Q(t)^{1/2}\ll_y (Z/T)^y$ on $I_T$ by the argument of Lemma~\ref{lem:euler}(a). Their combined exponent $y+1/(2y)$ is minimized at $y=1/\sqrt2$, where it equals $\sqrt2$. The sieve and spatial Cauchy--Schwarz contribute $L^{3/2}Z^{-3}$, leading to the saving $L^{-\rho}$ with $\rho=3/2-\sqrt2$.
\end{remark}

\section{A Sharper First Moment}\label{sec:refinement}

The loss in Section~\ref{sec:freq} comes in part from allowing $G_a$ to fill an interval of length comparable to $L$. For a narrow smooth weight, the translates indexed by the divisors of $a$ can occupy much less space. We estimate their union before applying Plancherel. We give the details of the first-moment argument of Aquila~\cite[Sections~1--2]{Aquila} for the continuous seminorm arising from \eqref{eq:scale}. This allows us to use the same sieve for both proofs.

\subsection{Reduction to a Continuous Seminorm}\label{sec:continuous}
Throughout this section $N$ is sufficiently large and even, and $0\le j<J$. For $g\in L^1(\mathbb R)$ define
\[
 \mathcal I_j(g)=\sum_{a\in\A_j}\frac{\mathcal B(a)}a
 \int_{\mathbb R}\left|\sum_{d\mid a}\mu(d)g(\log d-x)\right|\,dx .
\]
Changing the variable of integration shows that $\mathcal I_j$ is translation invariant. For $f,g\in L^1(\mathbb R)$ the triangle inequality gives
\[
 \bigl|\mathcal I_j(f)-\mathcal I_j(g)\bigr|
 \le \mathcal I_j(f-g)
 \le \|f-g\|_1\sum_{a\in\A_j}\frac{\mathcal B(a)\tau(a)}a .
\]
The sum is finite for fixed $N,j$, so $\mathcal I_j$ is a continuous seminorm on $L^1(\mathbb R)$.

Write $W=\|w\|_\infty\Sg(N)N$. By Sections~\ref{sec:discard}--\ref{sec:cofactor}, in particular \eqref{eq:scale}, every $g$ of bounded variation supported in $[-L/20,L/20]$ satisfies
\begin{equation}\label{eq:before}
 \frac{S_N(g)}{W}
 \ll \sum_{j=0}^{J-1}\frac{L}{Z_j^3}\,\mathcal I_j(g)
      +L^{-5}\bigl(\|g\|_{\mathrm{sup}}+\Var(g)\bigr),
 \qquad \|g\|_{\mathrm{sup}}=\sup_x|g(x)|.
\end{equation}
We apply \eqref{eq:before} to the original weight. All smoothing below takes place inside $\mathcal I_j$. Thus the support restriction is imposed only once, and the variation term already accounts for point values at jump discontinuities.

Put
\[
 \beta=\frac1{\log 2},\qquad q=\log_2\beta-\frac12,\qquad
 A(v)=\frac{v^{\beta-q}}{(1+\log v)^{3/2}}\quad(v\ge1).
\]
Here $\log_2 v=\log v/\log 2$, so $0<q<1/2$ and $\beta-q=3/2-\delta_F$. For an absolute constant $C>0$ chosen below write
\begin{equation}\label{eq:Pdef}
 P_L(T)=T^{-1/2} A(\min(T,L))\bigl(1+\log^+(T/L)\bigr)^C,
 \qquad \log^+v=\max(0,\log v).
\end{equation}

\begin{proposition}[Smooth profiles]\label{prop:profile}
Suppose $\psi$ ranges over a family of smooth functions with common compact support and uniformly bounded derivatives of every order, including order zero. For $0<U\le L$, $b\in\mathbb R$ and $T=L/U$,
\begin{equation}\label{eq:profile}
 \mathcal I_j\bigl(\psi((\,\cdot-b)/U)\bigr)
 \ll e^{-s_j/20}L\, P_L(T).
\end{equation}
The implied constant is uniform in $j,N,U,b$ and may depend on the family.
\end{proposition}

\subsection{Counting Translated Intervals}\label{sec:walk}
We first prove the counting estimate needed for Proposition~\ref{prop:profile}. This is the specialization of~\cite[Lemma~3]{Aquila} to moment order one, with the final bin treated separately. For integers $k\ge0$ and $n_1,\ldots,n_k\ge0$, define
\[
 S_i=\sum_{h=1}^i n_h-i\quad(0\le i\le k),\qquad
 m_*=\min_{0\le i\le k} S_i,\qquad t=\min\{i:S_i=m_*\}.
\]
Use the convention $S_0=0$. The symbol $S_i$ in this subsection describes a walk on the integers.

\begin{lemma}\label{lem:walk}
Let $c=\sqrt2\log 2=2^{-q}$. If $0\le c_i\le c+\epsilon_i$, $\epsilon_i\ge0$ and $\max_i c_i\ll1$, then
\begin{equation}\label{eq:walk}
 \sum_{n_1,\ldots,n_k\ge0}
 2^{m_*/2}\left(1+\sum_{d=1}^{k-t}2^{-d}n_{t+d}\right)
 \prod_{i=1}^k\frac{c_i^{n_i}}{n_i!}
 \ll \exp\left(\sqrt2\sum_i\epsilon_i\right)A(2^k).
\end{equation}
The empty product gives the assertion for $k=0$.
\end{lemma}

\begin{proof}
First remove the terms involving $n_{t+d}$. For fixed $d\ge1$ group them according to $t=i$, and remove one point in bin $i+d$. The factor $n_{i+d}$ cancels against the factorial, leaving a factor $c_{i+d}$. For a given vector after removal there are at most two possible $i$. Indeed, reinsertion raises a suffix of the walk by one. If its old first minimum precedes that suffix, the first minimum stays there. Otherwise the new first minimum is either the old one or the first earlier visit to one above the old minimum. This also shows that the minimum increases by at most one. Summing $2^{-d}$ reduces the problem to the sum with the parenthesis replaced by $1$.

Enlarge the rates to $c+\epsilon_i$ and expand the corresponding exponential series. Each added point increases $2^{m_*/2}$ by a factor at most $\sqrt2$, which gives the exponential in \eqref{eq:walk}. At equal rates $c$ let $n_i$ be independent Poisson variables of mean one. With $a=-m_*$ and $b=S_k-m_*$, the remaining sum is
\begin{equation}\label{eq:tilt}
 e^k 2^{-qk}\,\mathbb E\left[2^{-(1/2-q)a-qb}\right].
\end{equation}
We claim that
\[
 \mathbb P(-m_*=a,\ S_k-m_*=b)
 \ll (a+1)(b+1)(1+k)^{-3/2}.
\]
For $k\ge3$ divide the increments into three blocks, the first and last of length $\lfloor k/3\rfloor$. The first block has all partial sums at least $-a$. In reverse order the last block has all partial sums at most $b$, since $S_k-S_i\le b$. Given these two blocks, the middle sum must take a prescribed value because $S_k=b-a$. Its largest point probability is $O(k^{-1/2})$ by Stirling's formula for the Poisson law.

For completeness, let $X_i$ be a walk from zero whose increments are independent copies of $Y-1$, where $Y\sim\mathrm{Poisson}(1)$. For this walk and its negative,
\[
 \mathbb P\left(\min_{0\le i\le n}X_i\ge-h\right)
 \ll (h+1)n^{-1/2}\qquad(n\ge1,\ h\in\mathbb Z_{\ge0}).
\]
Take $B=\lceil\sqrt n\rceil$ and assume $h<B$. Stop at the first exit $\tau$ from $(-h-1,B)$. A sufficiently long run of zero Poisson counts forces exit, giving a geometric tail in blocks for fixed $B,h$. The first two moments of either overshoot, conditional on its exit side, are bounded absolutely. Indeed the downward jump for the unreflected walk is at most one, and the Poisson tail satisfies $\mathbb P(Y\ge r+d\mid Y\ge r)\le1/d!$ for integers $r,d\ge0$ by comparing the series term by term. Reflecting interchanges the two sides. Applying optional stopping to $X_i$ and $X_i^2-i$ gives
\[
 \mathbb P(X_\tau\ge B)\ll (h+1)/B,\qquad
 \mathbb E\tau=\mathbb E X_\tau^2\ll (h+1)B.
\]
These identities follow first at $\tau\wedge m$ and then by letting $m\to\infty$, since before exit the walk is bounded and the exit value has finite second moment. Survival to $n$ requires upper exit or $\tau>n$. Markov's inequality gives the asserted bound.

The two independent outer blocks now give the claimed joint probability, with small $k$ covered by increasing the constant. Both $1/2-q$ and $q$ are positive. Summing over $a,b\ge0$ and using $e^k 2^{-qk}=2^{k(\beta-q)}$ proves the lemma.
\end{proof}

\subsection{The Fourier Estimate for a Smooth Profile}
\begin{proof}[Proof of Proposition~\ref{prop:profile}]
Fix $j$, abbreviate $Z=Z_j$, $z=e^Z$ and $s=s_j$, and set $v_r=(\log r)/L$ for primes $r\le z$. For a finite set $E$ of these primes put
\[
 D_E f(x)=\sum_{F\subseteq E}(-1)^{|F|}
             f\left(x+\sum_{r\in F}v_r\right),\qquad f(x)=\psi(Tx).
\]
Translation invariance removes $b$, and the substitution $x\mapsto -Lx$ in the integral defining $\mathcal I_j$ gives $L\|D_E f\|_1$ when $E$ is the set of distinct primes dividing $a$. For $j\ge1$ use $1\le e^{-s/20}a^{1/Z}$ on $\A_j$. For $j=0$ the same inequality holds with the factor $e^{25}$ on the right. Extending to all $z$-smooth integers and summing the positive powers of each prime gives
\begin{equation}\label{eq:sets}
 \mathcal I_j\bigl(\psi((\,\cdot-b)/U)\bigr)
 \ll L e^{-s/20}\sum_E b(E)\|D_Ef\|_1,\qquad
 b(E)=\prod_{r\in E}b_r,\qquad b_r=\frac{\mathcal B(r)}{r^{1-1/Z}-1}.
\end{equation}
For $r\le z$ we have $b_r\ge 1/r$ and
\[
 b_r-\frac1r\ll \frac1{r^2}+\frac{\log r}{Zr},\qquad
 \sum_{r\le z}\left(b_r-\frac1r\right)\ll1 .
\]
Indeed $r^{1/Z}\le e$, $r^{1/Z}-1\ll(\log r)/Z$ and $1-r^{-1+1/Z}$ is bounded away from zero. Use Lemma~\ref{lem:primes}(a) for the sum.

\paragraph{Support and frequency blocks.}
Let $\mathcal U_E$ be the union of the translates, by the negative subset sums of the $v_r$, of an interval of length $C_0/T$ containing the support of $f$. Cauchy--Schwarz and Plancherel give
\begin{equation}\label{eq:fk}
 \|D_E f\|_1\ll |\mathcal U_E|^{1/2}
    \sum_{R=1,2,4,\ldots}
    \left(\int_{\mathcal D_R}|\widehat f(\xi)|^2
       \prod_{r\in E}|1-e^{i\xi v_r}|^2\,d\xi\right)^{1/2},
\end{equation}
where $\mathcal D_1=\{|\xi|\le2\}$ and $\mathcal D_R=\{R<|\xi|\le2R\}$ for $R\ge2$. The support bound is applied to the full function before its Fourier transform is split into blocks.

Fix $R$, put $V=\min(R,L)$, $k=\lfloor\log_2 V\rfloor$, and group the $v_r$ into
\[
 I_i=(2^{-i},2^{1-i}]\quad(1\le i\le k),\qquad I_0=(0,2^{-k}].
\]
Let $n_i$ count the elements of $E$ in bin $i$. Use $m_*,t$ from Lemma~\ref{lem:walk} for bins $1,\ldots,k$. For each choice of a subset from the first $t$ bins, the smaller increments shift the interval by at most the sum of those increments. This is the interval covering argument of Ford~\cite[Lemma~3.1(v)]{Ford}. It gives
\begin{align*}
 |\mathcal U_E|&\le
  2^{\sum_{i=1}^{t} n_i}
 \left(C_0/T+2^{-k}n_0+\sum_{i=t+1}^k2^{1-i}n_i\right),\\
 |\mathcal U_E|^{1/2}&\ll
   (1+V/T)^{1/2}2^{m_*/2}
   \left(1+n_0+\sum_{d=1}^{k-t}2^{-d}n_{t+d}\right).
\end{align*}

\paragraph{Prime sums within a block.}
For $v_r\in I_i$ put $w_r=1$ except when $i=0$ and $R\le L$, in which case put $w_r=Rv_r$. Define
\[
 M_i=\sum_{v_r\in I_i}b_rw_r,\qquad
 Q_i=\sup_{\xi\in\mathcal D_R}\sum_{v_r\in I_i}
       b_rw_r^{-1}|1-e^{i\xi v_r}|^2,\qquad c_i=(M_iQ_i)^{1/2},
\]
where the sums are over $r\le z$. We show that $c_0\ll1$ and
\begin{equation}\label{eq:rates}
 c_i\le\sqrt2\log 2+\epsilon_i,\quad c_i\ll1\quad(1\le i\le k),\qquad
 \sum_{i=1}^k\epsilon_i\ll1+\log(1+\log^+(R/L)),\qquad \epsilon_i\ge0.
\end{equation}
When $R\le L$, we have $Rv_r\le2$ in $I_0$ and $|1-e^{i\xi v_r}|\le2Rv_r$. Thus $M_0+Q_0\ll1$ by summing $(R/L)(\log r)/r$ up to $e^{2L/R}$ and using the bounded total excess of the $b_r$. For $R>L$ the last bin contains only primes at most $e^2$.

In bin $i\ge1$ set $y=L2^{-i}\ge1$. Both sums defining $M_i,Q_i$ are nonnegative, so after accounting for the excesses of $b_r$ we may extend $1/r$ to all primes in $(e^y,e^{2y}]$. The excesses cost $O(1)$ in total. Each full bin has bounded mass by Mertens' theorem. For an absolute $\gamma>0$, partial summation with the prime number theorem used in Lemma~\ref{lem:primes}(b) gives
\[
 \sum_{e^y<r\le e^{2y}}\frac{\cos(\xi\log r/L)}r
 =\int_y^{2y}\frac{\cos(\xi v/L)}v\,dv+
 O\left((1+y)^2(1+R/L)e^{-\gamma\sqrt y}\right)
 \quad (|\xi|\le2R).
\]
This follows by differentiating $\cos(\xi\log u/L)/u$, whose derivative is $O((1+R/L)u^{-2})$. Taking $\xi=0$ gives main term $\log 2$ for the mass. When $k\ge1$ we have $R\ge2$, so for $\xi\in\mathcal D_R$ integration by parts bounds the cosine integral by $O(2^i/R)$. The bounds $O(2^i/R)$ sum to $O(1)$ over $i\le k$. The displayed error is summable over dyadic $y\ge C_1(1+\log(2+R/L))^3$ for a sufficiently large absolute $C_1$, since $1+R/L$ is absorbed by $e^{\gamma\sqrt y/2}$. The remaining bins number $O(1+\log(1+\log^+(R/L)))$ and cost $O(1)$ each. Using $|1-e^{ix}|^2=2-2\cos x$ and
$\sqrt{M_i Q_i}\le(2M_i+Q_i)/(2\sqrt2)$ now proves \eqref{eq:rates}.

\paragraph{Summing over the prime sets.}
For fixed counts $\mathbf n=(n_0,\ldots,n_k)$ let $\sum_{E:\mathbf n}$ denote the corresponding sum. Write $\omega_E=\prod_{r\in E}w_r$. Expanding powers and dropping the distinctness restriction gives
\[
 \sum_{E:\mathbf n}b(E)\omega_E\le \prod_{i=0}^k\frac{M_i^{n_i}}{n_i!},
 \quad
 \sum_{E:\mathbf n}\frac{b(E)}{\omega_E}\prod_{r\in E}|1-e^{i\xi v_r}|^2
 \le \prod_{i=0}^k\frac{Q_i^{n_i}}{n_i!}\quad(\xi\in\mathcal D_R).
\]
Each unordered choice occurs in $\prod_i n_i!$ orders. Cauchy--Schwarz in $E$ with these two weights, followed by integration in the second factor, bounds the sum with weights $b(E)$ of the square roots in \eqref{eq:fk} for this block by
\[
 \|\widehat f\,\mathbf1_{\mathcal D_R}\|_2
   \prod_{i=0}^k\frac{c_i^{n_i}}{n_i!}
 \ll_K \frac{\sqrt R}{T}(1+R/T)^{-K}
   \prod_{i=0}^k\frac{c_i^{n_i}}{n_i!}.
\]
The Fourier decay is uniform for each fixed $K$, since $\widehat f(\xi)=T^{-1}\widehat\psi(\xi/T)$. Insert the support bound. The sum over $n_0$ costs at most $(1+c_0)e^{c_0}$ times the remaining bound. Lemma~\ref{lem:walk} and \eqref{eq:rates} show that the block contributes to the sum in \eqref{eq:sets}, before the factor $L e^{-s/20}$, at most a constant times
\begin{equation}\label{eq:block}
 \frac{\sqrt R}{T}(1+R/T)^{-K}(1+V/T)^{1/2}
 A(V)\bigl(1+\log^+(R/L)\bigr)^C.
\end{equation}
Here $2^k\le V<2^{k+1}$, so $A(2^k)\asymp A(V)$.

For $1\le x\le y$ the ratio $A(x)/A(y)$ is at most
$(x/y)^{\beta-q}(1+\log(y/x))^{3/2}\ll1$. Thus for $R\le T$ the bound in \eqref{eq:block} is $O((R/T)^{1/2}P_L(T))$. For $R>T$, the ratio $A(V)/A(\min(T,L))$ is at most $(R/T)^{\beta-q}$, and the ratio of the logarithmic factors is at most $(1+\log(R/T))^C$. Since $V\le R$, taking $K=5$ bounds \eqref{eq:block} divided by $P_L(T)$ by a constant times
\[
 (R/T)^{1-5+\beta-q}\bigl(1+\log(R/T)\bigr)^C
 = (R/T)^{-5/2-\delta_F}\bigl(1+\log(R/T)\bigr)^C .
\]
Both dyadic sums converge uniformly in $T$ and $L$. This proves \eqref{eq:profile}.
\end{proof}

\subsection{Intervals and Triangles}\label{sec:intervals}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Fix an even, nonnegative $\chi\in C_c^\infty((-1,1))$ with integral one. Put $\chi_U(x)=U^{-1}\chi(x/U)$ and $g_U=g*\chi_U$. For any starting radius $U_0>0$,
\begin{equation}\label{eq:telescope}
 g=g_{U_0}+\sum_{\nu\ge0}\bigl(g_{U_\nu/2}-g_{U_\nu}\bigr),
 \qquad U_\nu=2^{-\nu}U_0 ,
\end{equation}
in $L^1(\mathbb R)$. By continuity of $\mathcal I_j$ we can pass to the limit of the finite telescoping sums. For a smooth profile $g(x)=\psi((x-b)/U)$ at radius $U\le L$, Proposition~\ref{prop:profile} gives $\mathcal I_j(g)\ll e^{-s_j/20}L^2 B_L(U)$, where
\begin{equation}\label{eq:cost}
 B_L(U)=\frac{P_L(L/U)}{L}=
 \begin{cases}
  U^{-1}\Phi(U/L),&1\le U\le L,\\[2pt]
  \Phi(1/L)\,U^{1/2}(1+\log(1/U))^C,&0<U<1 .
 \end{cases}
\end{equation}

\paragraph{Interval weights.}
Let $g$ be the indicator of an interval $I$ with endpoints $b_1,b_2$ in $[-L/20,L/20]$. For positive length $U_0=b_2-b_1$, the initial term $g_{U_0}$ is a translate and dilate of the fixed profile $\mathbf1_{[0,1]}*\chi$. Put $J_0(x)=\mathbf1_{(0,\infty)}(x)$. Each difference in \eqref{eq:telescope} is the difference of two translates, at $b_1,b_2$, of
\[
 \psi_0(\,\cdot/U_\nu),\qquad
 \psi_0=J_0*(\chi_{1/2}-\chi).
\]
The function $\psi_0$ is smooth and supported in $[-1,1]$ because the kernels have equal integrals. For $U\ge1$,
\[
 \frac{B_L(U)}{\Phi(1/L)}
 \le U^{-(1-\delta_F)}(1+\log U)^{3/2}.
\]
This is summable over the halving sequence above one, uniformly in $U_0$, by grouping radii in $[2^d,2^{d+1})$. Below one, the second line of \eqref{eq:cost} is summable in the same way. Thus
\[
 \mathcal I_j(\mathbf1_I)\ll e^{-s_j/20}L^2\Phi(1/L).
\]
This also holds for a singleton, whose continuous seminorm vanishes. Since $\sum_{j\ge0}s_j^3e^{-s_j/20}<\infty$ and $L^{-5}\ll\Phi(1/L)$, \eqref{eq:before} proves
\[
 S_N(\mathbf1_I)\ll W\Phi(1/L)
\]
for every choice of endpoint conventions, including a singleton.

For a general $g$ as in part (i), order the distinct sample points $\log d-L/2$ in the central interval over all the primes in the sum as $x_1<\cdots<x_m$. If there are none the assertion is immediate. Put $v_i=g(x_i)$ and $v_{m+1}=0$. On the sample points and outside the central interval, $g$ agrees with
\[
 \sum_{i=1}^m(v_i-v_{i+1})\mathbf1_{[x_1,x_i]} .
\]
Including a point to the right of the support shows that the sum of the absolute coefficients is at most $\Var(g)$. Subadditivity gives (i).

\paragraph{Triangular weights.}
For $g(x)=(H-|x-c|)_+$ take $U_0=H$. The first term in \eqref{eq:telescope} is $H$ times a smooth profile at scale $H$, obtained by convolving $(1-|x|)_+$ with $\chi$. For the differences, write $J_1(x)=x_+$ and use
\[
 g(x)=J_1(x-c+H)-2J_1(x-c)+J_1(x-c-H).
\]
Each of the three terms contributes its coefficient times a translate of $U_\nu\psi_1(\,\cdot/U_\nu)$, where $\psi_1=J_1*(\chi_{1/2}-\chi)$. The masses and first moments of the two kernels agree, so $\psi_1$ vanishes outside $[-1,1]$. In particular all the profiles used here have support in $[-2,2]$.

At $U_\nu\ge1$ the bound for a profile of amplitude $U_\nu$ is now proportional to $U_\nu B_L(U_\nu)=\Phi(U_\nu/L)$, and
\[
 \Phi(2^{-\nu}H/L)\le 2^{-\nu\delta_F}\Phi(H/L).
\]
The finer radii contribute a total $O(\Phi(1/L))$ by the second line of \eqref{eq:cost}, even with the additional factor $U_\nu$. Consequently
\[
 \mathcal I_j(g)\ll e^{-s_j/20}L^2\Phi(H/L).
\]
Use \eqref{eq:before} again, noting that $L^{-5}(H+2H)\ll L^{-4}\ll\Phi(1/L)\le\Phi(H/L)$. This proves (ii).
\end{proof}

\subsection{The Sharper Transition Error}\label{sec:strongproof}
\begin{proof}[Proof of Theorem~\ref{thm:beyond}]
Keep $D_0,D_-,B$ and $H=h+B\ell$ from Section~\ref{sec:proofs}. The second difference there reduces the error to $O_w(NL^{-6})+O(S_N(g))$, with $g(y)=(H-|y+B\ell|)_+$. For sufficiently large $N$,
\[
 H\ge1,\qquad B\ell+H=h+2B\ell\le L/20.
\]
By Theorem~\ref{thm:sharp}(ii) the second term is $O_w(\Sg(N)N\Phi(H/L))$. The function $\Phi$ is increasing, and for $0<x\le y\le1$ with $y\le Bx$,
\[
 \frac{\Phi(y)}{\Phi(x)}\le B^{\delta_F}(1+\log B)^{3/2}.
\]
Apply this with $x=(h+\ell)/L$ and $y=H/L$. The error $NL^{-6}$ is absorbed uniformly since $\Phi(x)\ge\Phi(1/L)=L^{-\delta_F}(1+\ell)^{-3/2}$. At fixed $h/L=\delta>0$ the same comparison with factor two gives $\Phi(x)\ll\Phi(\delta)$ once $\ell/L\le\delta$. The use of Lemma~\ref{lem:low} still leaves the threshold ineffective.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:forms}]
The identity for $A_D(N)$ in Section~\ref{sec:proofs} and Theorem~\ref{thm:beyond} give (i), since $N^{1/2}L^2=o(N\Phi(1/L))$. In (ii) the same section reduces the additional error to
\[
 |\mathcal E|\ll_w NL^{-6}+
 \int_{\log D-\log 2}^{\log D}
 S_N\bigl(\mathbf1_{(-B\ell,\,u-L/2]}\bigr)\,du,\qquad D=\sqrt N e^H.
\]
The intervals lie in $[-L/20,L/20]$ for large $N$ and their indicators have variation at most two. By Theorem~\ref{thm:sharp}(i) and the fixed integration length,
\[
 |\mathcal E|\ll_w \Sg(N)N\Phi(1/L)
 \le \Sg(N)N\Phi\bigl((H+\ell)/L\bigr).
\]
Theorem~\ref{thm:beyond} with $h=H$ completes the proof.
\end{proof}

\section{A Numerical Consistency Check}\label{sec:numerics}

We evaluated $A_D(N)$ numerically for two values of $N$, using a smallest-prime-factor table up to $2\cdot10^7$, the weight $w(t)=\exp\{-0.01/((t-0.34)(0.49-t))\}$ on $(0.34,0.49)$ and $w=0$ elsewhere, and $D=N^{1/2}e^{h}$. We enumerated the squarefree divisors of $N-p$ and computed $c_w$ by numerical quadrature. We evaluated $R_w$ separately by testing $N-p$ for primality, excluding proper prime powers. Table~\ref{tab:num} lists $A_D(N)/M$ and $R_w(N)/M$ with $M=c_w\Sg(N)N$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rccccc@{}}
\toprule
$N$ & $h=0$ & $h=1$ & $h=2$ & $h=4$ & $R_w(N)/M$\\
\midrule
$10{,}000{,}000$ & $1.0010$ & $0.9988$ & $0.9970$ & $0.9949$ & $0.9936$\\
$19{,}999{,}998$ & $0.9993$ & $0.9994$ & $0.9998$ & $1.0004$ & $0.9997$\\
\bottomrule
\end{tabular}
\caption{Numerical ratios for $D=N^{1/2}e^{h}$, rounded to four decimals.}
\label{tab:num}
\end{table}

For these two examples $L/100$ is approximately $0.161$ and $0.168$, respectively. Only $h=0$ lies in the stated $h$-range. The other columns illustrate the behavior at larger cutoffs. The computations give no quantitative test of the asymptotic error bound.

\section{The Remaining Problem}\label{sec:open}

Let $K=N^{1/2}e^{-H}$ with $0\le H\le L/100$. By Corollary~\ref{cor:forms}(ii), a lower bound $R_w(N)\ge b\Sg(N)N$ implies
\[
 \frac{T_K(N)}{\Sg(N)N}\le c_w-b+C_w\Phi(x_H)
\]
for a constant $C_w>0$. The loss tends to zero if $H=o(L)$. For $H=\delta L$ with fixed $0<\delta\le1/100$ it is at most $C_w\Phi(2\delta)$ once $\ell/L\le\delta$. In the other direction, a fixed margin in the upper bound for $T_K$ suffices if $\delta$ is small enough.

\begin{corollary}[A sufficient one-sided estimate]\label{cor:sufficient}
For each fixed $w$ as above and $0<\eta<c_w$, there exists $\delta_0(w,\eta)>0$ with the following property. Suppose that for some fixed $0<\delta\le\delta_0(w,\eta)$ and every sufficiently large even $N$,
\[
 T_{N^{1/2-\delta}}(N)\le(c_w-\eta)\Sg(N)N .
\]
Then $R_w(N)\ge(\eta/2)\Sg(N)N$ for every sufficiently large even $N$.
\end{corollary}
\begin{proof}
Take $C_w\ge1$ bounding the implied constant in Corollary~\ref{cor:forms}(ii). Since $\Phi$ is increasing and tends to zero at zero, choose $0<\delta_0\le1/100$ such that $C_w\Phi(2\delta_0)\le\eta/2$. Set $H=\delta L$. Once $\ell/L\le\delta$, the error is at most $(\eta/2)\Sg(N)N$. Subtracting the assumed upper bound gives the claim.
\end{proof}

We have not evaluated $\delta_0$ numerically. The threshold for $N$ remains ineffective. The normalized error from Lemma~\ref{lem:low} is $O_w(L^{-6})=o_w(\Phi(x_H))$ uniformly in $H$, so one may absorb it by increasing the threshold. The argument gives no specific admissible exponent such as $0.49$. Proving the hypothesis requires control of the M\"obius weights on the cofactors $(N-p)/k$. That parity-sensitive estimate remains open. A proof for all even $N>2$ would also require covering the finite range below the asymptotic threshold.

\section*{Acknowledgments}
I thank Wren Aquila for explaining in personal correspondence why the uniformity in translation and scale in~\cite{Aquila} applies to the profiles in the triangular decomposition of the first version, for pointing out the support condition, and for indicating how the variation estimate sharpens Corollary~\ref{cor:forms}(ii).

\section*{Declarations}
Parts of the drafting and checking of this note were assisted by AI systems. All mathematical statements and their verification are the responsibility of the author.

\end{document}